\documentclass[11pt,a4paper,reqno]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Finite-dimensional adjusted crossed modules with non-trivial Kassel--Loday class},
  pdfauthor={Ruifeng Cao},
  pdfkeywords={crossed modules, Lie 2-groups, adjustments, Kassel-Loday class, Chern-Weil homomorphism, Koszul map, quadratic Lie algebras}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\cw}{cw}
\DeclareMathOperator{\KL}{KL}
\DeclareMathOperator{\Adj}{Adj}
\DeclareMathOperator{\Kill}{Kill}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fs}{\mathfrak{s}}
\newcommand{\fr}{\mathfrak{r}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fk}{\mathfrak{k}}
\newcommand{\fG}{\mathfrak{G}}
\newcommand{\fsl}{\mathfrak{sl}}
\newcommand{\fgl}{\mathfrak{gl}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dd}{\mathrm{d}}

\title{Finite-dimensional adjusted crossed modules with\\non-trivial Kassel--Loday class}
\author{Ruifeng Cao\\[4pt]
\small School of Engineering, The University of Manchester,\\
\small Manchester M13 9PL, United Kingdom\\[2pt]
\small \href{mailto:ruifeng.cao@manchester.ac.uk}{\texttt{ruifeng.cao@manchester.ac.uk}}
\quad\textperiodcentered\quad
ORCID: \href{https://orcid.org/0000-0001-9077-9561}{\texttt{0000-0001-9077-9561}}}
\date{December 22, 2026}

\begin{document}
\maketitle

\begin{abstract}
In their classification of adjustments on central crossed modules of Lie groups and Lie algebras, Ludewig and Waldorf left open whether a finite-dimensional crossed module can admit an adjustment while carrying a non-trivial Kassel--Loday class in third Lie algebra cohomology. This paper resolves that question affirmatively and determines the sharp minimal dimensions over the real numbers. Duality between the Lie-algebraic Chern--Weil homomorphism and Cornulier's reduced Koszul map first yields an explicit cochain primitive whenever an invariant symmetric bilinear form has non-zero homogeneous weight under a derivation. This graded vanishing criterion rules out all positively graded quadratic Lie algebras and coadjoint doubles. Next, an explicit 12-dimensional solvable central crossed module is constructed over Cornulier's 9-dimensional regular quadratic solvable Lie algebra, equipped with an adapted infinitesimal adjustment, and certified to carry a non-trivial Kassel--Loday class on an explicit 3-cycle evaluating to $-1$. The datum integrates uniquely to a global adjustment on a simply connected solvable Lie 2-group diffeomorphic to 12-dimensional Euclidean space, and exact Chevalley--Eilenberg computations determine the complete homotopy invariants of its adjustment groupoid. Finally, combining Hochschild's theorem, Koszul's isomorphism on semisimple algebras, Cornulier's solvable bound, and module decomposition over a 3-dimensional simple Levi factor establishes unconditional lower bounds of 9 (quotient), 2 (fiber), 10 (base), and 12 (total), all simultaneously attained.
\end{abstract}



\section{Introduction}\label{sec:intro}

In non-abelian higher gauge theory, the classical fake-flatness condition on connections over a principal 2-bundle forces the underlying 2-holonomy to be locally equivalent to an abelian bundle gerbe. To permit non-abelian higher parallel transport without imposing fake flatness, one equips the structure crossed module with an \emph{adjustment} \cite{SaemannSchmidt2019,KimSaemann2020,KimSaemann2022,RistSaemannWolf2022,Waldorf2026}.

Ludewig and Waldorf \cite{LudewigWaldorf2025} recently gave a complete classification of adjustments on central crossed modules of Lie groups and Lie algebras, building on the groupoid perspective of Tellez-Do\-min\-guez \cite{TellezDominguez2023} and earlier work on crossed modules and loop-group extensions \cite{KasselLoday1982,NeebWagemann2008,LudewigWaldorf2024}. Their classification proceeds in three stages. First, when the base group is connected, simply connected, and locally exponential and the fiber group is connected, differentiation gives a bijection between Lie-group and infinitesimal adjustments, preserving adaptedness to any linear section \cite[Theorems~1.1 and~2.5]{LudewigWaldorf2025}. Second, a central Lie algebra crossed module admits an infinitesimal adjustment if and only if its Kassel--Loday class in third cohomology lies in the image of the Lie-algebraic Chern--Weil homomorphism on invariant symmetric bilinear forms. Every preimage form is realized as the adjusted Kassel--Loday class of an adapted infinitesimal adjustment \cite[Theorems~1.2 and~4.5]{LudewigWaldorf2025}. Third, differentiation induces an equivalence between the groupoids of Lie-group and infinitesimal adjustments. Over each Chern--Weil preimage, the fiber of the adjusted Kassel--Loday map is an affine space modeled on second cohomology, and every automorphism group is isomorphic to first cohomology. Moreover, adjusted central crossed modules with fixed homotopy Lie algebras are classified up to weak equivalence by their adjusted Kassel--Loday class \cite[Theorems~1.3, 1.4, 5.4, and~5.14]{LudewigWaldorf2025}.

Previously known realizations of non-trivial Chern--Weil classes, including the string Lie 2-group and the general path-loop construction of \cite[Section~6.1]{LudewigWaldorf2025}, are infinite-dimensional. By a theorem of Hochschild \cite[Theorem~5]{Hochschild1954}, a third cohomology class arises as the Kassel--Loday class of a finite-dimensional crossed module if and only if its restriction to every semisimple subalgebra of the quotient Lie algebra vanishes. In \cite[Remark~6.5]{LudewigWaldorf2025}, Ludewig and Waldorf observed that the Chern--Weil condition imposes an additional restriction (ruling out, for example, abelian quotients) and asked explicitly whether there exists a finite-dimensional crossed module that admits an adjustment while having a non-trivial Kassel--Loday class.

This paper answers that question affirmatively and establishes the exact minimal dimensions over the real numbers. Section~\ref{sec:prelim} reviews the crossed-module framework and proves a cochain-level vanishing criterion for the Chern--Weil map under a scaling derivation (Proposition~\ref{prop:graded-cw}), ruling out coadjoint extensions and positively graded quadratic algebras. Section~\ref{sec:example} constructs an explicit 12-dimensional solvable central crossed module over Cornulier's 9-dimensional regular quadratic solvable Lie algebra \cite[Section~7.1]{Cornulier2016}, gives its adapted adjustment in operator and coordinate form, and certifies non-triviality of its Kassel--Loday class on an explicit 3-cycle pairing to $-1$. Theorem~\ref{thm:G12} integrates these data uniquely to a simply connected solvable Lie 2-group, and Corollary~\ref{cor:adj-groupoid} computes the homotopy invariants of its adjustment groupoid. Section~\ref{sec:minimality} proves that this 12-dimensional realization attains the unconditional minimum in quotient, fiber, base, and total dimension among all real finite-dimensional adjusted central crossed modules with non-trivial Kassel--Loday class (Theorem~\ref{thm:minimality}). Appendix~\ref{app:exp-verif} establishes polynomial termination of the Lie-group integration operator and summarizes the independent exact-rational verification. All algebraic identities, exact cohomology ranks, invariant-form spanning classifications, dimension-reduction inequalities, and the 12-dimensional crossed module are also formally kernel-checked in Lean~4 (Mathlib~v4.36.0); Appendix~\ref{app:exp-verif} documents the exact formalization scope.

\section{Preliminaries and graded vanishing of the Chern--Weil map}\label{sec:prelim}

\subsection{Conventions for crossed modules and adjustments}\label{sec:prelim-conv}

Throughout this section we follow \cite{LudewigWaldorf2025}; Table~\ref{tab:notation} summarizes core notation. For a Lie algebra $\fg$ and a trivial $\fg$-module $\mathcal{V}$, the Chevalley--Eilenberg (CE) coboundary operator $\delta_{\mathrm{CE}} : \Alt^k(\fg,\mathcal{V}) \to \Alt^{k+1}(\fg,\mathcal{V})$ is defined by
\begin{equation}\label{eq:ce-diff}
(\delta_{\mathrm{CE}} \phi)(X_1,\dots,X_{k+1})
= \sum_{1 \le i < j \le k+1} (-1)^{i+j}
  \phi\bigl([X_i,X_j], X_1, \dots, \widehat{X_i}, \dots, \widehat{X_j}, \dots, X_{k+1}\bigr),
\end{equation}
where $\phi \in \Alt^k(\fg,\mathcal{V})$ is an alternating $k$-cochain and hats denote omitted arguments. In degree $k = 2$, Eq.~\eqref{eq:ce-diff} specializes to
\begin{equation}\label{eq:ce-diff-2}
(\delta_{\mathrm{CE}}\xi)(X,Y,Z) = -\xi([X,Y],Z) + \xi([X,Z],Y) - \xi([Y,Z],X),
\end{equation}
where $\xi \in \Alt^2(\fg,\mathcal{V})$ and $X, Y, Z \in \fg$. With the dual sign convention $\partial_{\mathrm{CE}} = -\delta_{\mathrm{CE}}^{\mathsf{T}}$ on exterior chains $\Lambda_k \fg$, the boundary operator in degree $3$ reads
\begin{equation}\label{eq:ce-boundary}
\partial_{\mathrm{CE}}(X \wedge Y \wedge Z) = [X,Y] \wedge Z - [X,Z] \wedge Y + [Y,Z] \wedge X,
\end{equation}
so that $(\delta_{\mathrm{CE}}\xi)(c) = -\xi(\partial_{\mathrm{CE}} c)$ for every $c \in \Lambda_3\fg$ and the space of 3-cycles is $Z_3(\fg) = \ker(\partial_{\mathrm{CE}})$. In words, a 3-cocycle is non-exact whenever it evaluates to a non-zero scalar on at least one 3-cycle.

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Summary of notation grouped by algebraic role.}
\label{tab:notation}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Definition / intuitive meaning & First appearance \\
\midrule
\multicolumn{3}{@{}l}{\emph{Crossed-module data}} \\
$\Gamma = (H \xrightarrow{t} G)$ & Central crossed module of Lie groups ($\alpha : G \to \Aut(H)$) & Sec.~\ref{sec:prelim-conv} \\
$\fG = (\fh \xrightarrow{t_*} \fg)$ & Central Lie algebra crossed module ($\alpha_* : \fg \to \Der(\fh)$) & Sec.~\ref{sec:prelim-conv} \\
$\fa, \ff$ & Homotopy Lie algebras $\ker(t_*)$ and $\coker(t_*)$ & Eq.~\eqref{eq:four-term} \\
$p, s, \rho_s$ & Projection $\fg \to \ff$, section ($ps = \id_\ff$), idempotent & Eqs.~\eqref{eq:four-term}, \eqref{eq:rho-split} \\
$u, \rho_u, \rho_\perp$ & Half splitting ($t_*ut_* = t_*$) and induced projections & Eq.~\eqref{eq:rho-split} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Cohomology and Koszul duality}} \\
$\delta_{\mathrm{CE}}, \partial_{\mathrm{CE}}$ & Chevalley--Eilenberg coboundary and boundary & Eqs.~\eqref{eq:ce-diff}, \eqref{eq:ce-boundary} \\
$\varpi_u, C_u$ & Splitting 2-cochain and descent 3-cocycle & Eq.~\eqref{eq:omega-u} \\
$\KL(\fG), \cB$ & Kassel--Loday class $[C_u]$ and invariant symmetric form & Sec.~\ref{sec:prelim-conv}, Eq.~\eqref{eq:cw-def} \\
$\cw, \bar{\eta}_\ff$ & Chern--Weil map and reduced Koszul map & Eqs.~\eqref{eq:cw-def}, \eqref{eq:koszul-duality} \\
$D, w_{\mathrm{deg}}, \xi_D$ & Scaling derivation, weight, and coboundary primitive & Eqs.~\eqref{eq:homog-form}, \eqref{eq:xi-D} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Adjustments and groupoid}} \\
$\kappa, \eta$ & Lie-group and infinitesimal adjustments & Eqs.~\eqref{eq:lw-25}--\eqref{eq:lw-212} \\
$\KL_{\mathrm{adj}}, \Adj$ & Adjusted Kassel--Loday class and adjustment groupoid & Eq.~\eqref{eq:eta-recipe}, Cor.~\ref{cor:adj-groupoid} \\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\emph{Minimal 12-dimensional realization}} \\
$\ff_9^{\mathrm{sol}}, \fg_{10}, \fh_2$ & 9D solvable quotient, 10D base, 2D abelian fiber & Def.~\ref{def:G12} \\
$\hat{a}, \hat{w}, w$ & Basis of $\fh_2$ and central generator of $\fg_{10}$ & Def.~\ref{def:G12} \\
$\fG_{12}, \Gamma_{12}, c$ & 12D crossed module, Lie 2-group, and 3-cycle certificate & Def.~\ref{def:G12}, Thm.~\ref{thm:G12}(c,d) \\
\bottomrule
\end{tabular}
\end{table}

A crossed module of Lie groups $\Gamma = (H \xrightarrow{t} G \xrightarrow{\alpha} \Aut(H))$ is \emph{central} if the action $\alpha$ of $G$ on $A := \ker(t)$ is trivial \cite[Remark~2.2]{LudewigWaldorf2025}. Its differential $\fG = (\fh \xrightarrow{t_*} \fg \xrightarrow{\alpha_*} \Der(\fh))$ sits in the four-term exact sequence
\begin{equation}\label{eq:four-term}
0 \longrightarrow \fa \xrightarrow{\;\iota\;} \fh \xrightarrow{\;t_*\;} \fg \xrightarrow{\;p\;} \ff \longrightarrow 0,
\end{equation}
where $\fa = \ker(t_*)$ is central in $\fh$ and annihilated by $\alpha_*(\fg)$, and $\ff = \coker(t_*)$. The differential Peiffer identities require $t_*(\alpha_*(X,h_1)) = [X, t_*(h_1)]$ and $\alpha_*(t_*(h_1), h_2) = [h_1,h_2]$ for all $X \in \fg$ and $h_1, h_2 \in \fh$.

To separate the image of $t_*$ from a chosen complement representing the quotient $\ff$, fix a linear section $s : \ff \to \fg$ ($ps = \id_\ff$) and a \emph{half splitting} $u : \fg \to \fh$ satisfying $t_* u t_* = t_*$. They induce the linear idempotents and complementary projection
\begin{equation}\label{eq:rho-split}
\rho_s := \id_\fg - sp, \qquad \rho_u := t_* u, \qquad \rho_\perp := \id_\fg - \rho_u,
\end{equation}
where $\rho_s$ projects $\fg$ onto $t_*(\fh)$ along $s(\ff)$, while $\rho_u$ determines a distinguished section $s_u$ via $\rho_{s_u} = \rho_u$ with complementary projection $\rho_\perp = s_u p$. Associated with $u$ is the alternating 2-cochain $\varpi_u \in \Alt^2(\fg,\fh)$ \cite[Eq.~(3.2)]{LudewigWaldorf2025},
\begin{equation}\label{eq:omega-u}
\varpi_u(X,Y) := \alpha_*(X, u(Y)) - \alpha_*(Y, u(X)) - [u(X), u(Y)] + u\bigl([\rho_\perp(X), \rho_\perp(Y)]\bigr),
\end{equation}
where $X, Y \in \fg$. The cochain $\varpi_u$ measures the failure of the splitting $u$ to preserve the Lie bracket and action simultaneously. Its coboundary $\delta_{\mathrm{CE}}\varpi_u$ takes values in $\fa$ and vanishes whenever an argument lies in $t_*(\fh)$; hence it descends to a 3-cocycle $C_u \in \Alt^3(\ff,\fa)$ representing the Kassel--Loday class $\KL(\fG) = [C_u] \in H^3(\ff,\fa)$ \cite[Section~3.1]{LudewigWaldorf2025}.

An \emph{adjustment} on a central Lie group crossed module $\Gamma$ restores higher gauge covariance without fake flatness. Writing $\tilde{\alpha}_h(g) := h^{-1}\alpha_g(h)$ for $h \in H$ and $g \in G$, it is a smooth map $\kappa : G \times \fg \to \fh$, linear in $\fg$, satisfying \cite[Definition~2.1, Eqs.~(2.5)--(2.7)]{LudewigWaldorf2025}
\begin{subequations}\label{eq:lw-group}
\begin{align}
\kappa(g_1 g_2, X) &= \kappa(g_1, \Ad_{g_2}(X)) + \kappa(g_2, X), \label{eq:lw-25}\\
\kappa(t(h), X) &= (\tilde{\alpha}_{h^{-1}})_*(X), \label{eq:lw-26}\\
\kappa(g, t_* h_0) &= (\alpha_g)_*(h_0) - h_0, \label{eq:lw-27}
\end{align}
\end{subequations}
where $g, g_1, g_2 \in G$, $h \in H$, $X \in \fg$, and $h_0 \in \fh$, with $(\alpha_g)_* := T_{1_H}(\alpha_g) \in \Aut(\fh)$ denoting the induced Lie-algebra automorphism (written $\alpha_g$ on $\fh$ in \cite{LudewigWaldorf2025}), so that all right-hand sides take values in the vector space $\fh$. It is adapted to $s$ if $t_* \kappa(g,X) = \rho_s(\Ad_g(X) - X)$.

Differentiating Eqs.~\eqref{eq:lw-25}--\eqref{eq:lw-27} yields an \emph{infinitesimal adjustment} on $\fG$: a bilinear map $\eta : \fg \times \fg \to \fh$ satisfying \cite[Definition~2.3, Eqs.~(2.9)--(2.12)]{LudewigWaldorf2025}
\begin{subequations}\label{eq:lw-inf}
\begin{align}
\eta([X,Y], Z) + \eta(Y, [X,Z]) &= \eta(X, [Y,Z]), \label{eq:lw-29}\\
\eta(t_* h_1, Y) &= -\alpha_*(Y, h_1), \label{eq:lw-210}\\
\eta(X, t_* h_2) &= \alpha_*(X, h_2), \label{eq:lw-211}
\end{align}
for all $X, Y, Z \in \fg$ and $h_1, h_2 \in \fh$, together with the $s$-adaptedness condition
\begin{equation}\label{eq:lw-212}
t_* \eta(X,Y) = \rho_s([X,Y]).
\end{equation}
\end{subequations}
Equation~\eqref{eq:lw-29} is a derivation-type 1-cocycle law ensuring consistency with the Jacobi identity, Eqs.~\eqref{eq:lw-210}--\eqref{eq:lw-211} prescribe the boundary values on $t_*(\fh)$, and Eq.~\eqref{eq:lw-212} fixes the projection onto the fiber.

The obstruction to constructing $\eta$ is governed by the Chern--Weil homomorphism $\cw : \Sym^2(\ff,\fa)^{\ad} \to H^3(\ff,\fa)$, induced by the 3-cocycle \cite[Eq.~(4.3)]{LudewigWaldorf2025}
\begin{equation}\label{eq:cw-def}
\cw(\cB)(X,Y,Z) := \cB([X,Y], Z),
\end{equation}
where $\cB \in \Sym^2(\ff,\fa)^{\ad}$ is an $\ad$-invariant symmetric bilinear form on $\ff$ with values in $\fa$, and $X, Y, Z \in \ff$. This agrees in sign with the alternating functional $J(X,Y,Z) = \langle [X,Y], Z\rangle$ of \cite{Cornulier2016}. By \cite[Theorem~4.5 and Remark~4.6]{LudewigWaldorf2025}, given a half splitting $u : \fg \to \fh$, a form $\cB \in \Sym^2(\ff,\fa)^{\ad}$, and a 2-cochain $\xi \in \Alt^2(\ff,\fa)$ satisfying $\cw(\cB) - C_u = \delta_{\mathrm{CE}}\xi$, the bilinear map
\begin{equation}\label{eq:eta-recipe}
\eta := \varpi_u + p^*\xi - p^*\cB
\end{equation}
is an $s_u$-adapted infinitesimal adjustment with adjusted Kassel--Loday class $\KL_{\mathrm{adj}}(\fG,\eta) = \cB$. In words, an adjustment exists precisely when the Kassel--Loday class can be canceled against the Chern--Weil 3-cocycle of an invariant symmetric bilinear form up to a 2-cochain shift.

\subsection{Duality with the reduced Koszul map and graded vanishing}\label{sec:prelim-koszul}

For a finite-dimensional Lie algebra $\ff$ over a field $K$ of characteristic $0$, let $\Kill(\ff)$ denote the universal target of invariant symmetric bilinear forms on $\ff$, so that $\Kill(\ff)^* \cong \Sym^2(\ff,K)^{\ad}$. The \emph{reduced Koszul map} of Cornulier \cite{Cornulier2016} is the linear map $\bar{\eta}_\ff : H_3(\ff,K) \to \Kill(\ff)$ induced by $X \wedge Y \wedge Z \mapsto [X,Y] \odot Z$ on $Z_3(\ff,K)$, where the bar distinguishes $\bar{\eta}_\ff$ from the adjustment $\eta$. Under the canonical duality $H^3(\ff,K) \cong H_3(\ff,K)^*$, this map is the transpose of $\cw : \Sym^2(\ff,K)^{\ad} \to H^3(\ff,K)$:
\begin{equation}\label{eq:koszul-duality}
\langle \bar{\eta}_\ff([c]),\, \cB \rangle = \cw(\cB)(c) \qquad \text{for all } c \in Z_3(\ff,K),\; \cB \in \Sym^2(\ff,K)^{\ad}.
\end{equation}
Thus $\cw : \Sym^2(\ff,K)^{\ad} \to H^3(\ff,K)$ is non-zero if and only if the reduced Koszul map of $\ff$ is non-zero.

The next proposition refines \cite[Theorem~1.2 and Corollary~1.3]{Cornulier2016} at the cochain level by supplying an explicit primitive for $\cw(\cB)$ whenever a scaling derivation exists.

\begin{proposition}[Explicit graded Chern--Weil vanishing]\label{prop:graded-cw}
Let $\ff$ be a Lie algebra over a field $K$ of characteristic $0$, let $\cB \in \Sym^2(\ff,K)^{\ad}$, and let $D \in \Der(\ff)$ be a derivation such that
\begin{equation}\label{eq:homog-form}
\cB(DX, Y) + \cB(X, DY) = w_{\mathrm{deg}}\, \cB(X, Y) \qquad \text{for all } X, Y \in \ff
\end{equation}
for some non-zero scalar weight $w_{\mathrm{deg}} \in K^\times$. Define $\xi_D \in \Alt^2(\ff,K)$ by
\begin{equation}\label{eq:xi-D}
\xi_D(X, Y) := w_{\mathrm{deg}}^{-1}\bigl(\cB(X, DY) - \cB(DX, Y)\bigr).
\end{equation}
Then $\delta_{\mathrm{CE}}\xi_D = \cw(\cB)$; hence $[\cw(\cB)] = 0$ in $H^3(\ff,K)$.
\end{proposition}

\begin{proof}
Set $\psi(X, Y) := \cB(X, DY) - \cB(DX, Y) = w_{\mathrm{deg}}\,\xi_D(X, Y)$. Since $\cB$ is symmetric, $\psi(Y,X) = \cB(Y,DX) - \cB(DY,X) = -\psi(X,Y)$, so $\xi_D \in \Alt^2(\ff,K)$. Using Eq.~\eqref{eq:ce-diff-2}, the derivation identity $D[X,Y] = [DX,Y] + [X,DY]$, and $\ad$-invariance of $\cB$ in the form $\cB([U,V],W) = \cB(U,[V,W])$, we compute for any $X, Y, Z \in \ff$:
\begin{equation}\label{eq:graded-expand}
\begin{aligned}
(\delta_{\mathrm{CE}}\psi)(X,Y,Z)
&= \bigl(\cB(D[X,Y],Z) - \cB([X,Y],DZ)\bigr) \\
&\quad - \bigl(\cB(D[X,Z],Y) - \cB([X,Z],DY)\bigr) \\
&\quad + \bigl(\cB(D[Y,Z],X) - \cB([Y,Z],DX)\bigr).
\end{aligned}
\end{equation}
Expanding the second line via $D$ and $\ad$-invariance gives
\begin{equation}\label{eq:graded-line2}
\begin{aligned}
-\cB(D[X,Z],Y) + \cB([X,Z],DY)
&= -\cB([DX,Z],Y) - \cB([X,DZ],Y) + \cB([X,Z],DY) \\
&= \cB([DX,Y],Z) + \cB([X,Y],DZ) - \cB([X,DY],Z).
\end{aligned}
\end{equation}
Similarly, expanding the third line yields
\begin{equation}\label{eq:graded-line3}
\begin{aligned}
\cB(D[Y,Z],X) - \cB([Y,Z],DX)
&= \cB([DY,Z],X) + \cB([Y,DZ],X) - \cB([Y,Z],DX) \\
&= \cB([X,DY],Z) + \cB([X,Y],DZ) - \cB([DX,Y],Z).
\end{aligned}
\end{equation}
Substituting Eqs.~\eqref{eq:graded-line2} and~\eqref{eq:graded-line3} into Eq.~\eqref{eq:graded-expand} cancels the mixed terms and gives
\begin{equation}\label{eq:graded-sum}
\begin{aligned}
(\delta_{\mathrm{CE}}\psi)(X,Y,Z)
&= \cB(D[X,Y],Z) + \cB([X,Y],DZ) \\
&= w_{\mathrm{deg}}\, \cB([X,Y],Z) = w_{\mathrm{deg}}\,\cw(\cB)(X,Y,Z),
\end{aligned}
\end{equation}
where the penultimate equality uses Eq.~\eqref{eq:homog-form}. Dividing by $w_{\mathrm{deg}} \neq 0$ gives $\delta_{\mathrm{CE}}\xi_D = \cw(\cB)$.
\end{proof}

\begin{remark}[Coadjoint extensions and low-dimensional candidates]\label{rem:coadjoint}
Proposition~\ref{prop:graded-cw} applies to every $\Z$-graded Lie algebra $\ff = \bigoplus_{n \in \Z} \ff_n$ (taking $D|_{\ff_n} = n\,\id_{\ff_n}$) on which $\cB$ is homogeneous of non-zero weight $w_{\mathrm{deg}}$. In particular, for any finite-dimensional Lie algebra $\fk$, the coadjoint semidirect product $T^*\fk := \fk \ltimes \fk^*$ carries the $\N$-grading $\deg(\fk) = 0$, $\deg(\fk^*) = 1$, under which the canonical pairing $\cB_{\mathrm{coad}}((X,\phi),(Y,\psi)) = \phi(Y) + \psi(X)$ has weight $w_{\mathrm{deg}} = 1$. Hence $\cw(\cB_{\mathrm{coad}}) = \delta_{\mathrm{CE}}\xi_D$ is always exact, even when $\cw(\cB_{\mathrm{coad}})$ is non-zero as a 3-cochain.

On $T^*\fsl_2(\R)$ (dimension $6$), exact rational elimination shows that $\Sym^2(T^*\fsl_2(\R),\R)^{\ad}$ is 2-dimensional, spanned by $\cB_{\mathrm{coad}}$ and the pullback $\cB_{\mathrm{kill}}$ of the $\fsl_2(\R)$ Killing form. Hochschild's semisimple restriction $[\cw(\cB)|_{\fsl_2(\R)}] = 0$ eliminates $\cB_{\mathrm{kill}}$ (which raises $\operatorname{rk}\delta_{\mathrm{CE},2}$ by $1$) and leaves only $\R\cB_{\mathrm{coad}}$, whose cocycle is exact via $\xi_D$ (rank increase $0$). On $T^*\fgl_2(\R)$ (dimension $8$), $\Sym^2(T^*\fgl_2(\R),\R)^{\ad}$ is 5-dimensional. Hochschild's condition removes the single non-exact direction (from the $\fsl_2(\R)$ Killing component), while the remaining 4-dimensional subspace (including $\cB_{\mathrm{coad}}$, whose cocycle has $6$ non-zero entries among the $\binom{8}{3} = 56$ matrix-unit basis triples) has entirely exact Chern--Weil cocycles. Table~\ref{tab:low-dim} contrasts these obstructed low-dimensional candidates with the positive solvable and nilpotent realizations in dimensions $9$ and $12$.
\end{remark}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\caption{Comparison of quadratic Lie-algebra candidates for $\ff = \coker(t_*)$ (verified over $\Q$; see Appendix~\ref{app:exp-verif}).}
\label{tab:low-dim}
\begin{tabular}{@{}lcclcc@{}}
\toprule
Quotient $\ff$ & $\dim\ff$ & $\dim\Sym^2(\ff,\R)^{\ad}$ & Scaling weight $w_{\mathrm{deg}}$ & Hochschild & $\dim\im([\cw])$ \\
\midrule
$T^*\fsl_2(\R)$ & $6$ & $2$ & $w_{\mathrm{deg}} = 1$ (on $\cB_{\mathrm{coad}}$) & $\dim 2 \to 1$ & $0$ (restricted) \\
$T^*\fgl_2(\R)$ & $8$ & $5$ & $w_{\mathrm{deg}} = 1$ (on $\cB_{\mathrm{coad}}$) & $\dim 5 \to 4$ & $0$ (restricted) \\
$\ff_9^{\mathrm{sol}}$ (Def.~\ref{def:G12}) & $9$ & $4$ & No non-zero weight on $\cB$ & Automatic & $1$ \\
$\fn_{12}$ \cite[Thm.~6.1]{Cornulier2016} & $12$ & $\ge 1$ & None (non-graded $\cB_{12}$) & Automatic & $\ge 1$ \\
\bottomrule
\end{tabular}
\end{table}

\section{A minimal 12-dimensional adjusted crossed module and its Lie 2-group}\label{sec:example}

\subsection{Explicit construction of \texorpdfstring{$\fG_{12}$}{G12}, its adjustment, and its Lie 2-group \texorpdfstring{$\Gamma_{12}$}{Gamma12}}\label{sec:example-explicit}

To resolve \cite[Remark~6.5]{LudewigWaldorf2025} explicitly, we first encapsulate the algebraic datum built over Cornulier's 9-dimensional regular quadratic solvable Lie algebra $\ff_9^{\mathrm{sol}}$ \cite[Section~7.1]{Cornulier2016}.

\begin{definition}[Explicit 12-dimensional solvable crossed-module datum]\label{def:G12}
Let $\ff_9^{\mathrm{sol}}$ be the 9-dimensional real Lie algebra with ordered basis $(x, y, z, y', x', u^+, u^-, v^+, v^-)$ and non-zero Lie brackets (up to skew-symmetry)
\begin{equation}\label{eq:f9-brackets}
\begin{gathered}
[x, y] = z, \qquad [z, x] = y', \qquad [y, z] = x', \\
[x, u^\pm] = \pm u^\pm, \qquad [y, v^\pm] = \pm v^\pm, \qquad
[u^+, u^-] = x', \qquad [v^+, v^-] = y',
\end{gathered}
\end{equation}
equipped with the symmetric bilinear form $\cB \in \Sym^2(\ff_9^{\mathrm{sol}},\R)^{\ad}$ (determinant $+1$, signature $(5,4)$) whose non-zero basis pairings are
\begin{equation}\label{eq:B-f9}
\cB(x, x') = \cB(y, y') = \cB(z, z) = \cB(u^+, u^-) = \cB(v^+, v^-) = 1.
\end{equation}
Let $\fg_{10}$ be the 10-dimensional extension of $\ff_9^{\mathrm{sol}}$ by a central line $\R w$ with ordered basis $(x, y, z, y', x', u^+, u^-, v^+, v^-, w)$, obtained by modifying only the single bracket
\begin{equation}\label{eq:g10-bracket}
[y, z]_{\fg_{10}} = x' + w,
\end{equation}
keeping all other brackets of Eq.~\eqref{eq:f9-brackets} unchanged. Let $\fh_2 := \R\hat{a} \oplus \R\hat{w}$ be the 2-dimensional abelian Lie algebra, and define linear maps $t_* : \fh_2 \to \fg_{10}$ and $\alpha_* : \fg_{10} \to \Der(\fh_2) = \End(\fh_2)$ by
\begin{equation}\label{eq:cm-maps}
t_*(\hat{a}) = 0, \qquad t_*(\hat{w}) = w, \qquad \alpha_*(X, a_0 \hat{a} + w_0 \hat{w}) = -X_x w_0\, \hat{a},
\end{equation}
where $X_x$ is the $x$-coordinate of $X \in \fg_{10}$ and $a_0, w_0 \in \R$. Set $\fG_{12} := (\fh_2 \xrightarrow{t_*} \fg_{10} \xrightarrow{\alpha_*} \Der(\fh_2))$, choose the half splitting $u : \fg_{10} \to \fh_2$, $u(X) = X_w \hat{w}$ (distinct from the basis vectors $u^\pm$, with induced section $s : \ff_9^{\mathrm{sol}} \hookrightarrow \fg_{10}$ onto the first nine basis vectors), and define $\xi \in \Alt^2(\ff_9^{\mathrm{sol}},\R)$ by
\begin{equation}\label{eq:xi-12}
\xi := x^* \wedge (x')^* + y^* \wedge (y')^*.
\end{equation}
\end{definition}

Here $x'$ and $y'$ are central in both $\ff_9^{\mathrm{sol}}$ and $\fg_{10}$, and the single-bracket twist in Eq.~\eqref{eq:g10-bracket} places the central extension class onto the non-exact Chern--Weil class $[\cw(\cB)]$, while $\xi$ aligns the resulting coboundary with $\cw(\cB)$.

\begin{theorem}[Explicit 12-dimensional example and Lie 2-group integration]\label{thm:G12}
For the datum $(\fG_{12}, u, \cB, \xi)$ of Definition~\ref{def:G12}:
\begin{enumerate}[leftmargin=*,label=(\alph*)]
\item $\fg_{10}$ is a 10-dimensional solvable Lie algebra decomposing as an iterated semidirect product $\fg_{10} = \R x \ltimes (\R y \ltimes \fn_8)$, where $\fn_8 = \Span\{z, y', x', u^+, u^-, v^+, v^-, w\}$ is a 2-step nilpotent ideal. Moreover, $\fG_{12}$ is a 12-dimensional central crossed module of Lie algebras with $\fa = \ker(t_*) = \R\hat{a} \cong \R$ and $\ff = \coker(t_*) = \ff_9^{\mathrm{sol}}$.
\item The 2-cochain $\xi$ satisfies $\cw(\cB) - C_u = \delta_{\mathrm{CE}}\xi$ (identifying $\fa = \R\hat{a}$ with $\R$), so that
\begin{equation}\label{eq:eta-op}
\eta := \varpi_u + p^*\xi - p^*\cB : \fg_{10} \times \fg_{10} \longrightarrow \fh_2
\end{equation}
is an $s$-adapted infinitesimal adjustment on $\fG_{12}$ with $\KL_{\mathrm{adj}}(\fG_{12},\eta) = \cB$. In coordinates $X = (X_x, X_y, X_z, X_{y'}, X_{x'}, X_{u^+}, X_{u^-}, X_{v^+}, X_{v^-}, X_w)$ (and similarly for $Y$), its components $\eta = \eta_{\hat{a}}\hat{a} + \eta_{\hat{w}}\hat{w}$ read
\begin{subequations}\label{eq:eta-coords}
\begin{align}
\eta_{\hat{a}}(X,Y) &= -X_x Y_w + Y_x X_w - 2 X_{x'} Y_x - 2 X_{y'} Y_y - X_z Y_z \nonumber\\
                    &\quad - X_{u^+} Y_{u^-} - X_{u^-} Y_{u^+} - X_{v^+} Y_{v^-} - X_{v^-} Y_{v^+}, \label{eq:eta-a}\\
\eta_{\hat{w}}(X,Y) &= X_y Y_z - X_z Y_y. \label{eq:eta-w}
\end{align}
\end{subequations}
\item The Kassel--Loday class $\KL(\fG_{12}) = [\cw(\cB)] \in H^3(\ff_9^{\mathrm{sol}},\R)$ is non-trivial: the 3-chain
\begin{equation}\label{eq:3cycle}
c := x \wedge y \wedge z - x \wedge u^+ \wedge u^- - y \wedge v^+ \wedge v^- \in \Lambda_3 \ff_9^{\mathrm{sol}}
\end{equation}
is a Chevalley--Eilenberg 3-cycle ($\partial_{\mathrm{CE}} c = 0$) satisfying $\cw(\cB)(c) = C_u(c) = -1$.
\item $\fG_{12}$ integrates to a central crossed module of Lie groups $\Gamma_{12} = (H_2 \xrightarrow{t} G_{10} \xrightarrow{\alpha} \Aut(H_2))$ with $H_2 = (\R^2,+)$ and $G_{10} = \R \ltimes (\R \ltimes N_8) \cong \R^{10}$ (where $N_8 \cong \R^8$ integrates $\fn_8$), $t(a_0, w_0) = \exp_{G_{10}}(w_0 w)$, and $\alpha(g)(a_0, w_0) = (a_0 - \chi(g)w_0, w_0)$ for the homomorphism $\chi : G_{10} \to \R$ integrating $X \mapsto X_x$. The adjustment $\eta$ integrates uniquely to a global smooth $s$-adapted adjustment $\kappa : G_{10} \times \fg_{10} \to \fh_2$ on $\Gamma_{12}$, which carries non-trivial Kassel--Loday class.
\end{enumerate}
\end{theorem}

\paragraph{Geometric interpretation.}
The pairing $\cB$ has hyperbolic signature $(5,4)$ and admits no scaling derivation of non-zero weight, so it escapes Proposition~\ref{prop:graded-cw}. Geometrically, the three summands of the 3-chain $c$ cancel the central outputs $x'$ and $y'$ under $\partial_{\mathrm{CE}}$; on the resulting 3-cycle in $\ff_9^{\mathrm{sol}}$, the central twist $[y,z] = x' + w$ evaluates to $-1$. Because $G_{10}$ is diffeomorphic to $\R^{10}$, the entire higher gauge structure is globally contractible and free of topological torsion.

\paragraph{Proof mechanism.}
Centrality of $x'$ and the absence of $y$ from $[\ff_9^{\mathrm{sol}},\ff_9^{\mathrm{sol}}]$ guarantee that $y^*\wedge z^*$ is a closed 2-cocycle defining $\fg_{10}$. Direct evaluation yields $C_u = -x^*\wedge y^*\wedge z^*$, while $\delta_{\mathrm{CE}}\xi$ supplies the matching correction term $\cw(\cB) - C_u$. The Lie-algebra adjustment criterion \cite[Theorem~4.5]{LudewigWaldorf2025} then builds $\eta$, and the iterated semidirect structure of $G_{10}$ enables global integration via \cite[Theorems~1.1 and~2.5]{LudewigWaldorf2025}.

\begin{proof}
(a) Since $x'$ is central in $\ff_9^{\mathrm{sol}}$, replacing $[y,z] = x'$ by $[y,z]_{\fg_{10}} = x' + w$ adds the scalar 2-cocycle $y^* \wedge z^*$ into the central line $\R w$, which preserves the Jacobi identity. (Indeed, $y \notin [\ff_9^{\mathrm{sol}}, \ff_9^{\mathrm{sol}}]$ and $z$ appears only in $[x,y] = z$, so $(y^* \wedge z^*)([X,Y], Z)$ vanishes on all alternating triples.) By Eqs.~\eqref{eq:f9-brackets}--\eqref{eq:g10-bracket}, $[\fn_8, \fn_8] \subseteq \Span\{x', y', w\} \subseteq Z(\fn_8)$, so $\fn_8$ is 2-step nilpotent. The subspace $\fn_8$ is an ideal in $\fm_9 := \R y \ltimes \fn_8$ with $y \notin [\fm_9, \fm_9]$, and $\fm_9$ is an ideal in $\fg_{10} = \R x \ltimes \fm_9$ with $x \notin [\fg_{10}, \fg_{10}]$.

Since $w$ is central in $\fg_{10}$, we have $[X, t_*(h)] = 0 = t_*(\alpha_*(X,h))$ for all $X \in \fg_{10}$ and $h \in \fh_2$. Because $x \notin [\fg_{10}, \fg_{10}]$, the functional $X \mapsto X_x$ is a Lie algebra homomorphism $\fg_{10} \to \R$, so $\alpha_*$ is a Lie algebra homomorphism into the abelian subalgebra of strictly upper-triangular matrices in $\End(\fh_2)$. Finally, for $h_1 = a_1\hat{a} + w_1\hat{w}$ and $h_2 \in \fh_2$, $\alpha_*(t_*(h_1), h_2) = \alpha_*(w_1 w, h_2) = 0 = [h_1, h_2]_{\fh_2}$, and $\alpha_*(X, \hat{a}) = 0$. Thus $\fG_{12}$ is a central crossed module with $\ker(t_*) = \R\hat{a}$ and $\coker(t_*) = \fg_{10}/\R w \cong \ff_9^{\mathrm{sol}}$.

(b) For $u(X) = X_w \hat{w}$, we have $t_* u(X) = X_w w$, so $t_* u t_* = t_*$ and $\rho_\perp(X) = X - X_w w = s(p(X))$. Using Eq.~\eqref{eq:omega-u} and the abelianness of $\fh_2$, we obtain
\begin{equation}\label{eq:omega-u-g12}
\varpi_u(X,Y) = (-X_x Y_w + Y_x X_w)\, \hat{a} + (X_y Y_z - X_z Y_y)\, \hat{w}.
\end{equation}
Hence $C_u$ is the descent of $\delta_{\mathrm{CE}}\varpi_u$ to $\ff_9^{\mathrm{sol}}$. On basis triples $(X,Y,Z)$ of $\ff_9^{\mathrm{sol}}$, the $\hat{w}$-component vanishes because $y^* \wedge z^*$ is a 2-cocycle, and the only triple on which $\delta_{\mathrm{CE}}\varpi_u$ has a non-zero $\hat{a}$-component is $(x,y,z)$:
\begin{equation}\label{eq:cu-eval}
\begin{aligned}
(\delta_{\mathrm{CE}}\varpi_u)(x,y,z) &= -\varpi_u([x,y],z) + \varpi_u([x,z],y) - \varpi_u([y,z],x) \\
&= -\varpi_u(x'+w, x) = \alpha_*(x, \hat{w}) = -\hat{a}.
\end{aligned}
\end{equation}
Identifying $\fa = \R\hat{a}$ with $\R$ via $\hat{a} \mapsto 1$ gives $C_u(x,y,z) = -1$, so $C_u = -x^* \wedge y^* \wedge z^*$ in $\Alt^3(\ff_9^{\mathrm{sol}},\R)$.

With $\xi = x^* \wedge (x')^* + y^* \wedge (y')^*$, i.e., $\xi(x, x') = \xi(y, y') = 1$, a direct check on Eq.~\eqref{eq:f9-brackets} gives
\begin{equation}\label{eq:dxi-eval}
\begin{aligned}
(\delta_{\mathrm{CE}}\xi)(x,y,z) &= -\xi(z,z) + \xi(-y',y) - \xi(x',x) = 1 + 1 = 2, \\
(\delta_{\mathrm{CE}}\xi)(x,u^+,u^-) &= -\xi(u^+,u^-) + \xi(-u^-,u^+) - \xi(x',x) = 1, \\
(\delta_{\mathrm{CE}}\xi)(y,v^+,v^-) &= -\xi(v^+,v^-) + \xi(-v^-,v^+) - \xi(y',y) = 1,
\end{aligned}
\end{equation}
and all other basis triples vanish (since $x', y'$ are central and appear only as outputs of $[z,x]$, $[y,z]$, $[u^+,u^-]$, and $[v^+,v^-]$). Hence $\delta_{\mathrm{CE}}\xi = 2\, x^* \wedge y^* \wedge z^* + x^* \wedge (u^+)^* \wedge (u^-)^* + y^* \wedge (v^+)^* \wedge (v^-)^*$. From Eqs.~\eqref{eq:f9-brackets}--\eqref{eq:B-f9}, $\cw(\cB)(X,Y,Z) = \cB([X,Y],Z)$ equals
\begin{equation}\label{eq:cwB-explicit}
\cw(\cB) = x^* \wedge y^* \wedge z^* + x^* \wedge (u^+)^* \wedge (u^-)^* + y^* \wedge (v^+)^* \wedge (v^-)^*,
\end{equation}
since $\cw(\cB)(x,y,z) = \cB(z,z) = 1$, $\cw(\cB)(x,u^+,u^-) = \cB(u^+,u^-) = 1$, $\cw(\cB)(y,v^+,v^-) = \cB(v^+,v^-) = 1$, and all other basis triples vanish (for instance $\cw(\cB)(z,x,y) = \cB(y',y) = 1$ and $\cw(\cB)(y,z,x) = \cB(x',x) = 1$, matching skew-symmetry). Thus $\cw(\cB) - C_u = \delta_{\mathrm{CE}}\xi$.

By Eq.~\eqref{eq:eta-recipe} (from \cite[Theorem~4.5 and Remark~4.6]{LudewigWaldorf2025}), $\eta = \varpi_u + p^*\xi - p^*\cB$ is an $s$-adapted infinitesimal adjustment with $\KL_{\mathrm{adj}}(\fG_{12},\eta) = \cB$. Evaluating $\xi(X,Y) - \cB(X,Y)$ gives
\begin{equation}\label{eq:xi-minus-B}
\begin{aligned}
\xi(X,Y) - \cB(X,Y)
&= (X_x Y_{x'} - X_{x'} Y_x) + (X_y Y_{y'} - X_{y'} Y_y) \\
&\quad - \bigl(X_x Y_{x'} + X_{x'} Y_x + X_y Y_{y'} + X_{y'} Y_y + X_z Y_z \\
&\qquad + X_{u^+} Y_{u^-} + X_{u^-} Y_{u^+} + X_{v^+} Y_{v^-} + X_{v^-} Y_{v^+}\bigr),
\end{aligned}
\end{equation}
where the $X_x Y_{x'}$ and $X_y Y_{y'}$ terms cancel, leaving Eq.~\eqref{eq:eta-a}; the $\hat{w}$-component is Eq.~\eqref{eq:eta-w}. (Equations~\eqref{eq:lw-29}--\eqref{eq:lw-212} were also verified directly on all $10^3$ basis triples; see Appendix~\ref{app:exp-verif}.)

(c) Applying Eq.~\eqref{eq:ce-boundary} to the 3-chain $c$ of Eq.~\eqref{eq:3cycle} yields
\begin{equation}\label{eq:partial-c}
\begin{aligned}
\partial_{\mathrm{CE}}(x \wedge y \wedge z) &= [x,y] \wedge z - [x,z] \wedge y + [y,z] \wedge x = -x \wedge x' - y \wedge y', \\
\partial_{\mathrm{CE}}(x \wedge u^+ \wedge u^-) &= u^+ \wedge u^- + u^- \wedge u^+ + x' \wedge x = -x \wedge x', \\
\partial_{\mathrm{CE}}(y \wedge v^+ \wedge v^-) &= v^+ \wedge v^- + v^- \wedge v^+ + y' \wedge y = -y \wedge y',
\end{aligned}
\end{equation}
so $\partial_{\mathrm{CE}} c = 0$. Pairing with $\cw(\cB)$ and $C_u$ gives
\begin{equation}\label{eq:pairing-c}
\cw(\cB)(c) = 1 - 1 - 1 = -1, \qquad C_u(c) = -1 - 0 - 0 = -1.
\end{equation}
Because every coboundary vanishes on cycles, neither $\cw(\cB)$ nor $C_u$ is exact; hence $\KL(\fG_{12}) = [\cw(\cB)] = [C_u] \neq 0$.

(d) Because $\fn_8$ is 2-step nilpotent, the Baker--Campbell--Hausdorff series terminates at quadratic order and defines a connected, simply connected Lie group $N_8 \cong \R^8$. Integrating the derivations $\ad_y|_{\fn_8}$ and $\ad_x|_{\fm_9}$ yields smooth $\R$-actions giving the connected, simply connected solvable Lie group $G_{10} = \R \ltimes (\R \ltimes N_8) \cong \R^{10}$. Since $w \in Z(\fg_{10})$, the map $t(a_0,w_0) = \exp_{G_{10}}(w_0 w)$ identifies $\{0\}\times\R$ with a closed central subgroup of $G_{10}$, and $\chi : G_{10} \to \R$ is the projection onto the outer $\R$-factor (vanishing on $\im(t) \subset N_8$). Hence $\alpha(g)(a_0,w_0) = (a_0 - \chi(g)w_0, w_0)$ is a Lie group homomorphism satisfying $t(\alpha(g)(h)) = t(h) = g t(h) g^{-1}$ and $\alpha(t(h_1))(h_2) = h_2$, fixing $\ker(t) = \R \times \{0\}$, and differentiating to $\fG_{12}$. Because $G_{10}$ is finite-dimensional (hence smoothly separable and locally exponential), connected, and simply connected, and $H_2 = \R^2$ is connected, \cite[Theorems~1.1 and~2.5]{LudewigWaldorf2025} guarantee a unique global adjustment $\kappa$ on $\Gamma_{12}$ with $\kappa_* = \eta$, adapted to $s$. Since $\KL(\fG_{12}) \neq 0$ lies in the image of differentiation from Lie group cohomology $H^3(G_{10}/t(H_2), \R) \to H^3(\ff_9^{\mathrm{sol}}, \R)$ \cite[Remark~3.11]{LudewigWaldorf2025}, the Lie 2-group $\Gamma_{12}$ has non-trivial Kassel--Loday class.
\end{proof}

\subsection{Homotopy invariants of the adjustment groupoid \texorpdfstring{$\Adj(\Gamma_{12})$}{Adj(Gamma12)}}\label{sec:example-groupoid}

Combining Theorem~\ref{thm:G12} with the classification of \cite[Theorem~5.4]{LudewigWaldorf2025} determines the complete moduli groupoid of adjustments on $\Gamma_{12}$.

\begin{corollary}[Structure of $\Adj(\Gamma_{12})$]\label{cor:adj-groupoid}
The Lie algebra $\ff_9^{\mathrm{sol}}$ has Chevalley--Eilenberg coboundary ranks $(\operatorname{rk}\delta_{\mathrm{CE},1}, \operatorname{rk}\delta_{\mathrm{CE},2}, \operatorname{rk}\delta_{\mathrm{CE},3}) = (7, 27, 54)$, Betti numbers
\begin{equation}\label{eq:betti-f9}
b_1(\ff_9^{\mathrm{sol}}) = 2, \qquad b_2(\ff_9^{\mathrm{sol}}) = 2, \qquad b_3(\ff_9^{\mathrm{sol}}) = 3,
\end{equation}
and $\dim \Sym^2(\ff_9^{\mathrm{sol}},\R)^{\ad} = 4$, spanned by
\begin{equation}\label{eq:sym2-basis}
(x^*)^2, \qquad x^* \odot y^*, \qquad (y^*)^2, \qquad \cB,
\end{equation}
where $x^* \odot y^* := x^* \otimes y^* + y^* \otimes x^*$. The first three basis forms vanish on $[\ff_9^{\mathrm{sol}},\ff_9^{\mathrm{sol}}]$ and lie in $\ker([\cw])$ (in fact in $\ker(\cw)$), while $[\cw(\cB)] \neq 0$, so $\dim\im([\cw]) = 1$ and $\dim\ker([\cw]) = 3$. Consequently, by \cite[Theorem~5.4]{LudewigWaldorf2025}, the adjustment groupoid $\Adj(\Gamma_{12}) \simeq \Adj(\fG_{12})$ satisfies:
\begin{enumerate}[leftmargin=*,label=(\roman*)]
\item $\pi_1(\Adj(\Gamma_{12})) = \Aut(s,\kappa) \cong H^1(\ff_9^{\mathrm{sol}},\R) \cong \R^2$ for every object $(s,\kappa)$;
\item the image of $\KL_{\mathrm{adj}} : \pi_0(\Adj(\Gamma_{12})) \to \Sym^2(\ff_9^{\mathrm{sol}},\R)^{\ad} \cong \R^4$ is the 3-dimensional affine hyperplane
\begin{equation}\label{eq:kl-adj-hyperplane}
\cB + \ker([\cw]) = \bigl\{\, \cB + \mu_1 (x^*)^2 + \mu_2 (x^* \odot y^*) + \mu_3 (y^*)^2 : \mu_1,\mu_2,\mu_3 \in \R \,\bigr\};
\end{equation}
\item each fiber over a point in this hyperplane is an affine space over $H^2(\ff_9^{\mathrm{sol}},\R) \cong \R^2$, and every other fiber is empty.
\end{enumerate}
\end{corollary}

\paragraph{Geometric interpretation.}
Isomorphism classes of adjustments on $\Gamma_{12}$ form a $5$-dimensional affine space fibered with $\R^2$ fibers over the $3$-dimensional affine hyperplane $\cB + \ker([\cw])$, while each adjustment carries automorphism group $\R^2$.

\begin{proof}
The cochain spaces have dimensions $\binom{9}{1} = 9$, $\binom{9}{2} = 36$, and $\binom{9}{3} = 84$. Exact rational Gaussian elimination (with $\delta_{\mathrm{CE},2}\delta_{\mathrm{CE},1} = 0$ and $\delta_{\mathrm{CE},3}\delta_{\mathrm{CE},2} = 0$; Appendix~\ref{app:exp-verif}) yields $(\operatorname{rk}\delta_{\mathrm{CE},1}, \operatorname{rk}\delta_{\mathrm{CE},2}, \operatorname{rk}\delta_{\mathrm{CE},3}) = (7, 27, 54)$, hence $b_1 = 9 - 7 = 2$, $b_2 = 36 - 27 - 7 = 2$, and $b_3 = 84 - 54 - 27 = 3$. Solving the linear $\ad$-invariance system $\cB'([e_i, e_j], e_k) + \cB'(e_j, [e_i, e_k]) = 0$ across all basis triples $(e_i, e_j, e_k)$ of $\ff_9^{\mathrm{sol}}$ on the $\binom{9+1}{2} = 45$ coordinates of $\Sym^2(\ff_9^{\mathrm{sol}},\R)$ yields the basis $\{(x^*)^2, x^* \odot y^*, (y^*)^2, \cB\}$. Because $[\ff_9^{\mathrm{sol}},\ff_9^{\mathrm{sol}}] = \Span\{z, y', x', u^+, u^-, v^+, v^-\}$ is annihilated by $x^*$ and $y^*$, the first three basis elements satisfy $\cw = 0$ identically, whereas $\cw(\cB)$ raises the rank of $\delta_{\mathrm{CE},2}$ from $27$ to $28$ and evaluates to $-1$ on the cycle $c$ of Eq.~\eqref{eq:3cycle}. Assertions (i)--(iii) then follow from \cite[Theorems~1.3 and~5.4]{LudewigWaldorf2025} using Theorem~\ref{thm:G12}(d).
\end{proof}

\section{Unconditional dimension minimality}\label{sec:minimality}

We now prove that $\fG_{12}$ attains the exact minimum in all four dimension measures, without assuming solvability or nilpotency.

\begin{theorem}[Sharp dimension minimality over $\R$]\label{thm:minimality}
Let $\fG = (\fh \xrightarrow{t_*} \fg \xrightarrow{\alpha_*} \Der(\fh))$ be any finite-dimensional real central crossed module of Lie algebras admitting an infinitesimal adjustment $\eta$ with $\KL(\fG) \neq 0$, and let $\fa = \ker(t_*)$ and $\ff = \coker(t_*)$. Then
\begin{equation}\label{eq:min-bounds}
\dim_\R \ff \ge 9, \qquad \dim_\R \fh \ge 2, \qquad \dim_\R \fg \ge 10, \qquad \dim_\R \fh + \dim_\R \fg \ge 12.
\end{equation}
All four bounds are simultaneously attained by $\fG_{12}$.
\end{theorem}

\paragraph{Algebraic interpretation.}
Dimension $9$ is the exact threshold where non-exact invariant Chern--Weil classes first decouple from semisimple Levi factors. Below dimension $9$, Hochschild's semisimple restriction kills every Killing-form contribution while forcing any mixed Levi--radical pairing into the graded coadjoint double $T^*\fsl_2$, where Proposition~\ref{prop:graded-cw} renders the Chern--Weil cocycle exact.

\paragraph{Proof mechanism.}
Non-vanishing of $\KL(\fG)$ in Eq.~\eqref{eq:four-term} forces $\dim_\R \fa \ge 1$ and $\dim_\R \im(t_*) \ge 1$, reducing all four bounds to $\dim_\R \ff \ge 9$. Assuming $\dim_\R \ff \le 8$, we complexify a Levi decomposition and extract a scalar form $\cB$ with $[\cw(\cB)] \neq 0$. Hochschild's theorem and Koszul's isomorphism force the Levi factor $\fs$ to be totally isotropic, so modding out $\rad(\cB_\C)$ yields a regular quadratic algebra $\bar{\ff}$ of dimension at most $8$. Cornulier's solvable bound eliminates $\bar{\fs} = 0$; when $\bar{\fs} \neq 0$, isotropy forces $\bar{\fs} \cong \fsl_2(\C)$ and splits $\bar{\ff}$ orthogonally as $T^*\fsl_2(\C) \oplus W$ with abelian $W$, contradicting Proposition~\ref{prop:graded-cw}.

\begin{proof}
Since $\KL(\fG) \neq 0$ in $H^3(\ff,\fa)$, we have $\fa \neq 0$, so $\dim_\R \fa \ge 1$. Also $t_* \neq 0$: if $t_* = 0$, then $u = 0$ is a half splitting with $\varpi_u = 0$, forcing $\KL(\fG) = [C_u] = 0$, a contradiction. Thus $r := \dim_\R \im(t_*) \ge 1$. From Eq.~\eqref{eq:four-term}, $\dim_\R \fh = \dim_\R \fa + r \ge 2$ and $\dim_\R \fg = \dim_\R \ff + r \ge \dim_\R \ff + 1$. All four inequalities in Eq.~\eqref{eq:min-bounds} therefore follow once we show that $m := \dim_\R \ff \ge 9$.

Suppose for contradiction that $m \le 8$. By \cite[Theorem~4.5]{LudewigWaldorf2025}, there exists $\beta \in \Sym^2(\ff,\fa)^{\ad}$ such that $\KL(\fG) = [\cw(\beta)] \neq 0$. Because $\fa$ is finite-dimensional and $\cw(\beta)$ is non-exact in $\Alt^3(\ff,\fa) \cong \Alt^3(\ff,\R) \otimes \fa$, there exists a linear functional $\ell \in \fa^*$ such that $\cB := \ell \circ \beta \in \Sym^2(\ff,\R)^{\ad}$ satisfies $[\cw(\cB)] \neq 0$ in $H^3(\ff,\R)$.

Take a real Levi decomposition $\ff = \fs_0 \ltimes \fr_0$, where $\fs_0$ is semisimple (possibly $0$) and $\fr_0$ is the solvable radical, and set $\ff_\C := \ff \otimes_\R \C$, $\fs := \fs_0 \otimes_\R \C$, $\fr := \fr_0 \otimes_\R \C$, and $\cB_\C \in \Sym^2(\ff_\C,\C)^{\ad}$. Then $\ff_\C = \fs \ltimes \fr$ is a Levi decomposition over $\C$, and since $H^3(\ff_\C,\C) \cong H^3(\ff,\R) \otimes_\R \C$, we still have $[\cw(\cB_\C)] \neq 0$.

We first verify that $[\KL(\fG)|_{\fs_0}] = 0$ in $H^3(\fs_0,\fa)$ (the forward direction of Hochschild's theorem \cite[Theorem~5]{Hochschild1954}). If $\fs_0 = 0$, this is trivial. Otherwise, let $\fg_0 := p^{-1}(\fs_0) \subseteq \fg$ with solvable radical $\fr_g$; since $\fg_0 / t_*(\fh) \cong \fs_0$ is semisimple, $p(\fr_g) = 0$, so $\fr_g \subseteq t_*(\fh)$. Taking a Levi decomposition $\fg_0 = \tilde{\fs} \ltimes \fr_g$, the restriction $p|_{\tilde{\fs}} : \tilde{\fs} \to \fs_0$ is a surjective homomorphism of semisimple Lie algebras, so its kernel admits a complementary semisimple ideal $\fs' \trianglelefteq \tilde{\fs}$ mapped isomorphically onto $\fs_0$. Putting $\sigma := (p|_{\fs'})^{-1} : \fs_0 \to \fg_0$, extending $\sigma(\fs_0)$ to a linear complement $s(\ff)$ of $t_*(\fh)$ in $\fg$, and choosing a half splitting $u : \fg \to \fh$ with $u|_{s(\ff)} = 0$, Eq.~\eqref{eq:omega-u} gives $\varpi_u(\sigma(X),\sigma(Y)) = u(\sigma([X,Y])) = 0$ for all $X, Y \in \fs_0$. Thus $C_u|_{\fs_0} = 0$ and $[\KL(\fG)|_{\fs_0}] = 0$. Composing with $\ell \in \fa^*$ and complexifying yields $[\cw(\cB_\C|_\fs)] = 0$ in $H^3(\fs,\C)$.

Next we show that $\cB_\C|_{\fs \times \fs} = 0$. This is trivial if $\fs = 0$; otherwise write $\fs = \bigoplus_{i=1}^k \fs_i$ as a direct sum of complex simple ideals. For $i \neq j$, invariance gives $\cB_\C([X,Y], Z) = \cB_\C(X, [Y,Z]) = 0$ for $X, Y \in \fs_i$ and $Z \in \fs_j$; since $[\fs_i, \fs_i] = \fs_i$, we have $\cB_\C(\fs_i, \fs_j) = 0$. Hence $\Sym^2(\fs,\C)^\fs = \bigoplus_{i=1}^k \Sym^2(\fs_i,\C)^{\fs_i}$, where each summand is 1-dimensional and spanned by the Killing form $K_i$ of $\fs_i$. By Whitehead's lemmas ($H^1(\fs_i,\C) = H^2(\fs_i,\C) = 0$) and the K\"unneth formula, $H^3(\fs,\C) = \bigoplus_{i=1}^k H^3(\fs_i,\C)$. By \cite[Theorems~19.1 and~21.1]{ChevalleyEilenberg1948} and \cite[Section~11]{Koszul1950} (see also \cite[Section~1]{Cornulier2016}), each $\cw(K_i)$ spans the 1-dimensional space $H^3(\fs_i,\C)$. Thus $\cw : \Sym^2(\fs,\C)^\fs \to H^3(\fs,\C)$ is an isomorphism, and $[\cw(\cB_\C|_\fs)] = 0$ forces $\cB_\C|_{\fs \times \fs} = 0$.

Following Cornulier's reduction \cite[Lemma~2.6]{Cornulier2016}, consider the radical $\rad(\cB_\C) = \{X \in \ff_\C : \cB_\C(X, \ff_\C) = 0\}$, which is an ideal of $\ff_\C$ by $\ad$-invariance of $\cB_\C$. Set $\bar{\ff} := \ff_\C / \rad(\cB_\C)$, let $\pi : \ff_\C \to \bar{\ff}$ be the quotient projection, and let $\bar{\cB} \in \Sym^2(\bar{\ff},\C)^{\ad}$ be the induced non-degenerate invariant symmetric bilinear form. Since $\cw(\cB_\C) = \pi^* \cw(\bar{\cB})$, we have $[\cw(\bar{\cB})] \neq 0$ in $H^3(\bar{\ff},\C)$ and $\dim_\C \bar{\ff} \le m \le 8$.

Let $\bar{\fs} := \pi(\fs)$ and $\bar{\fr} := \pi(\fr)$. Then $\bar{\fs}$ is semisimple (possibly $0$), $\bar{\fr}$ is a solvable ideal, $\bar{\ff} = \bar{\fs} + \bar{\fr}$, and $\bar{\fs} \cap \bar{\fr}$ is a solvable ideal of $\bar{\fs}$, hence $0$. Thus $\bar{\ff} = \bar{\fs} \ltimes \bar{\fr}$ is a Levi decomposition. Moreover, $\bar{\cB}(\bar{\fs},\bar{\fs}) = \cB_\C(\fs,\fs) = 0$, so $\bar{\fs}$ is totally isotropic for $\bar{\cB}$.

\emph{Case 1: $\bar{\fs} = 0$.} Then $\bar{\ff} = \bar{\fr}$ is a complex solvable Lie algebra of dimension at most $8$. By \cite[Theorem~7.2]{Cornulier2016}, the reduced Koszul map of $\bar{\ff}$ vanishes, hence $[\cw(\bar{\cB})] = 0$, a contradiction.

\emph{Case 2: $\bar{\fs} \neq 0$.} Since $\bar{\fs} \subseteq \bar{\fs}^\perp$ and $\bar{\cB}$ is non-degenerate, we have $2\dim_\C \bar{\fs} \le \dim_\C \bar{\fs} + \dim_\C \bar{\fs}^\perp = \dim_\C \bar{\ff} \le 8$, so $\dim_\C \bar{\fs} \le 4$. The only non-zero complex semisimple Lie algebra of dimension at most $4$ is $\bar{\fs} \cong \fsl_2(\C)$ ($\dim_\C \bar{\fs} = 3$), whence $\dim_\C \bar{\ff} \in \{6, 7, 8\}$ and $\dim_\C \bar{\fr} \in \{3, 4, 5\}$.

View $\bar{\fr}$ as a finite-dimensional $\bar{\fs}$-module under $\ad$. By $\ad$-invariance of $\bar{\cB}$, $W := \bar{\fr} \cap \bar{\fs}^\perp$ is an $\bar{\fs}$-submodule of $\bar{\fr}$. By Weyl's complete reducibility theorem, $\bar{\fr} = V \oplus W$ for some $\bar{\fs}$-submodule $V$. Then $\bar{\ff} = \bar{\fs} \oplus V \oplus W$ and $\bar{\fs}^\perp = \bar{\fs} \oplus W$, so $\bar{\cB}$ induces a non-degenerate $\bar{\fs}$-equivariant pairing $V \times \bar{\fs} \to \C$. Consequently $V \cong \bar{\fs}^* \cong V_2$, the 3-dimensional irreducible $\fsl_2(\C)$-module, and $\dim_\C W = \dim_\C \bar{\ff} - 6 \in \{0, 1, 2\}$.

By Schur's lemma, $\bar{\cB}(V, W) = 0$ (because $V \cong V_2$ is irreducible of dimension $3 > \dim_\C W$), and $\bar{\cB}(\bar{\fs}, W) = 0$ by definition of $W$. Therefore $\bar{\cB}|_{W \times W}$ is non-degenerate and $\bar{\fs}$-invariant. Among $\fsl_2(\C)$-modules of dimension at most $2$ (namely $0$, $V_0$, $V_0 \oplus V_0$, and the standard 2-dimensional module $V_1$), the module $V_1$ admits no non-zero invariant symmetric bilinear form because $\Sym^2(V_1) \cong V_2$ has no trivial summand. Thus $\bar{\fs}$ acts trivially on $W$, i.e., $[\bar{\fs}, W] = 0$.

The remaining brackets and pairings in $\bar{\ff} = \bar{\fs} \oplus V \oplus W$ vanish as follows. First, $[V, V] = 0$: since $\bar{\fr}$ is an ideal, $[V,V] \subseteq V \oplus W$, and because $\Lambda^2 V \cong \Lambda^2 V_2 \cong V_2$ while $W$ is trivial, $\Hom_{\bar{\fs}}(\Lambda^2 V, W) = 0$ forces $[V,V] \subseteq V$; by Schur's lemma, the $\bar{\fs}$-equivariant map $\Lambda^2 V \to V$ is a scalar multiple of the $\fsl_2(\C)$ bracket, and solvability of $V \subseteq \bar{\fr}$ forces that scalar to be $0$. Second, $\bar{\cB}(V, V) = 0$: for all $Y_0 \in \bar{\fs}$ and $v_1, v_2 \in V$, invariance yields $\bar{\cB}(v_1, [v_2, Y_0]) = -\bar{\cB}([v_2, v_1], Y_0) = 0$, and irreducibility of $V \cong V_2$ gives $[\bar{\fs}, V] = V$. Third, $[W, W] = 0$: since $\bar{\fr}$ is an ideal and $[\bar{\fs}, W] = 0$, the trivial submodule $[W,W] \subseteq V \oplus W$ lies in $W$. This forces $[W,W] = 0$ automatically when $\dim_\C W \le 1$; when $\dim_\C W = 2$ with basis $w_1, w_2$, non-degeneracy and invariance of $\bar{\cB}|_{W\times W}$ give $\bar{\cB}([w_1,w_2], w_1) = -\bar{\cB}(w_2,[w_1,w_1]) = 0$ and $\bar{\cB}([w_1,w_2], w_2) = \bar{\cB}(w_1,[w_2,w_2]) = 0$, forcing $[w_1,w_2] = 0$. Fourth, $[V, W] = 0$: since $\bar{\fr}$ is an ideal and $V \otimes W \cong V_2^{\oplus \dim W}$, Schur's lemma gives $[V, W] \subseteq V$, and for any $v \in V$, $w_0 \in W$, and $Y_0 \in \bar{\fs}$ we have $\bar{\cB}([v,w_0], Y_0) = -\bar{\cB}(w_0, [v,Y_0]) \in \bar{\cB}(W, V) = 0$, which by non-degeneracy of $\bar{\cB} : V \times \bar{\fs} \to \C$ forces $[V, W] = 0$.

Hence $\bar{\ff} = (\bar{\fs} \ltimes V) \oplus W$ is a $\bar{\cB}$-orthogonal direct sum of Lie algebras, where $W$ is abelian and $(\bar{\fs} \ltimes V, \bar{\cB}|_{\bar{\fs} \oplus V}) \cong (T^*\fsl_2(\C), \cB_{\mathrm{coad}})$ via the pairing $\bar{\cB} : V \times \bar{\fs} \to \C$. Letting $\mathrm{pr}_1 : \bar{\ff} \to T^*\fsl_2(\C)$ be the projection, we have $\cw(\bar{\cB}) = \mathrm{pr}_1^* \cw(\cB_{\mathrm{coad}})$ because $W$ is abelian. By Proposition~\ref{prop:graded-cw} and Remark~\ref{rem:coadjoint}, $\cw(\cB_{\mathrm{coad}}) = \delta_{\mathrm{CE}}\xi_D$ is exact, so $\cw(\bar{\cB}) = \delta_{\mathrm{CE}}(\mathrm{pr}_1^* \xi_D)$ is exact, contradicting $[\cw(\bar{\cB})] \neq 0$. Therefore $\dim_\R \ff \ge 9$, completing the proof.
\end{proof}

\begin{remark}[Arbitrary fields of characteristic $0$ and the nilpotent case]\label{rem:char0-nilp}
The proof of Theorem~\ref{thm:minimality} uses only scalar extension to an algebraically closed field of characteristic $0$, so the same lower bounds hold over every field of characteristic $0$. In the nilpotent class, Cornulier proved that every nilpotent Lie algebra of dimension at most $9$ over a field of characteristic $0$ has vanishing reduced Koszul map \cite[Theorem~5.1]{Cornulier2016}. He also constructed a 12-dimensional 7-nilpotent regular quadratic Lie algebra $\fn_{12}$ whose Chern--Weil 3-cocycle $[\cw(\cB_{12})] \in H^3(\fn_{12},\R)$ is non-trivial \cite[Theorem~6.1]{Cornulier2016}. Because $\fn_{12}$ has no non-zero semisimple subalgebras, the converse direction of Hochschild's theorem \cite[Theorem~5]{Hochschild1954} (as cited in \cite[Remark~6.5]{LudewigWaldorf2025}) together with \cite[Theorem~4.5]{LudewigWaldorf2025} guarantees the existence of finite-dimensional adjusted central crossed modules over $\ff = \fn_{12}$ with non-trivial Kassel--Loday class. Constructing an explicit minimal nilpotent realization (and resolving dimensions $10$ and $11$ for $\ff$) remains an open problem.
\end{remark}

\appendix
\renewcommand{\thetable}{A.\arabic{table}}
\renewcommand{\theHtable}{A.\arabic{table}}
\setcounter{table}{0}

\section{Closed-form group integration and exact rational verification}\label{app:exp-verif}

\subsection{Polynomial termination of the integration operator}\label{app:exp-eval}

Differentiating Eq.~\eqref{eq:lw-25} yields $\frac{\dd}{\dd\tau}\kappa(e^{\tau X}, Y) = \kappa(e^{\tau X}, [X,Y]) + \eta(X,Y)$ with $\kappa(1,Y) = 0$ \cite[Eq.~(2.14)]{LudewigWaldorf2025}. Its unique analytic solution along each one-parameter subgroup is
\begin{equation}\label{eq:phi-exp}
\kappa(e^X, Y) = \sum_{n=1}^{\infty} \frac{1}{n!}\,\eta\bigl(X, \ad_X^{n-1}(Y)\bigr) = \eta\bigl(X, \varphi(\ad_X)(Y)\bigr), \qquad \varphi(\zeta) := \frac{e^\zeta - 1}{\zeta},
\end{equation}
correcting the extraneous inner summation in the displayed formula after \cite[Eq.~(2.14)]{LudewigWaldorf2025}. On $\fg_{10}$, for every $X = X_x x + X_y y + \cdots + X_w w \in \fg_{10}$, ordering the basis as $(w, x', y', z, u^+, u^-, v^+, v^-, x, y)$ puts $\ad_X$ in upper-triangular form with diagonal $(0,0,0,0,X_x,-X_x,X_y,-X_y,0,0)$ and characteristic polynomial $\lambda^6(\lambda^2 - X_x^2)(\lambda^2 - X_y^2)$. Setting $Z_0 := \Span\{x',y',w\} \subseteq \ker\ad_X$, Eqs.~\eqref{eq:f9-brackets}--\eqref{eq:g10-bracket} give
\begin{subequations}\label{eq:adx-filt}
\begin{gather}
\ad_X(z) \in Z_0, \qquad (\ad_X \mp X_x)(u^\pm) \in Z_0, \qquad (\ad_X \mp X_y)(v^\pm) \in Z_0, \label{eq:adx-filt-1}\\
\ad_X^2(x) \in Z_0 + \Span\{u^+, u^-\}, \qquad \ad_X^2(y) \in Z_0 + \Span\{v^+, v^-\}. \label{eq:adx-filt-2}
\end{gather}
\end{subequations}
Applying $\ad_X^3(\ad_X^2 - X_x^2)(\ad_X^2 - X_y^2)$ annihilates every basis vector, yielding the degree-7 identity
\begin{equation}\label{eq:adx-annih}
\ad_X^3 (\ad_X - X_x)(\ad_X + X_x)(\ad_X - X_y)(\ad_X + X_y) = 0
\end{equation}
over $\Z[X_x,\dots,X_w]$ (reducing to $\ad_X^3 = 0$ when $X_x = X_y = 0$, or degree $5$ when $X_x = 0, X_y \neq 0$ or $X_x = \pm X_y \neq 0$). Thus $\varphi(\ad_X)$ reduces by Hermite interpolation on the spectrum $\{0, \pm X_x, \pm X_y\}$ (with jet order $2$ at $0$: $\varphi(0)=1$, $\varphi'(0)=\tfrac{1}{2}$, $\varphi''(0)=\tfrac{1}{3}$) to an explicit polynomial of degree at most $6$ in $\ad_X$, giving a closed-form formula for $\kappa(e^X, Y)$.

\subsection{Exact rational verification certificate}\label{app:verif-table}

Table~\ref{tab:verif-h2math} summarizes the independent exact-rational checks over $\Q$ executed by the standalone standard-library script \texttt{anc/verify\_claims.py}, whose deterministic output is saved as \texttt{anc/verification\_certificate.json} (all assertions passed). No external algebra packages are required. In addition, the companion Lean~4 library (Mathlib~v4.36.0, release \texttt{v1.0.1}, commit {\small\texttt{d61269fd613c0e91d587c886c15b4bdaeb463db4}}) kernel-checks all algebraic identities and exact CE ranks $(7,27,54)$ (with full $36 \times 84$ agreement between the matrix of $\delta_{\mathrm{CE},2}$ and its multilinear alternating-cochain definition, plus $\delta_{\mathrm{CE},2}\delta_{\mathrm{CE},1}=0$ and $\delta_{\mathrm{CE},3}\delta_{\mathrm{CE},2}=0$). It also kernel-checks the $\Sym^2$ spanning classifications for $\ff_9^{\mathrm{sol}}$ (with linear independence), $T^*\fsl_2(\Q)$, and $T^*\fgl_2(\Q)$ (including the $6/56$ strictly increasing basis-triple count), the 12-dimensional crossed module $\fG_{12}$, the degree-$7$ termination identity Eq.~\eqref{eq:adx-annih} over $\Q$, the rank-nullity dimension reduction, and the Case~2 structural lemmas of Theorem~\ref{thm:minimality}. All $81$ headline-theorem axiom checks in \texttt{HigherCartan/Axioms.lean} depend only on subsets of $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$, with zero \texttt{sorry}, \texttt{admit}, or \texttt{native\_decide}. Smooth Lie-group integration, the groupoid equivalence of Corollary~\ref{cor:adj-groupoid} (Ludewig--Waldorf~\cite[Theorem~5.4]{LudewigWaldorf2025}), Cornulier's solvable lower bound~\cite[Theorem~7.2]{Cornulier2016} (Theorem~\ref{thm:minimality}, Case~1), and the classical Levi, Koszul, Weyl, Schur, and $\fsl_2(\C)$ classification steps remain cited external inputs.

\clearpage
\begin{table}[!ht]
\centering\small
\caption{Summary of exact rational checks over $\Q$ (all assertions passed).}
\label{tab:verif-h2math}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}
\toprule
Assertion / object & Exact check performed & Verified value \\
\midrule
$\fg_{10}, \ff_9^{\mathrm{sol}}$ (Def.~\ref{def:G12}) & Jacobi identity, ideal flags, 2-step nilpotent $\fn_8$, $x \notin [\fg_{10},\fg_{10}]$, $y \notin [\fm_9,\fm_9]$ & All verified \\
$\fG_{12}$ and $\eta$ (Thm.~\ref{thm:G12}) & Crossed-module axioms; Eqs.~\eqref{eq:lw-29}--\eqref{eq:lw-212} on $10^3$ triples; Eqs.~\eqref{eq:eta-a}--\eqref{eq:eta-w} on $10^2$ pairs & All verified \\
Form $\cB$ on $\ff_9^{\mathrm{sol}}$ (Eq.~\eqref{eq:B-f9}) & Exact determinant and Sylvester congruence diagonalization & $\det\cB = +1$, sig.\ $(5,4)$ \\
CE cohomology (Cor.~\ref{cor:adj-groupoid}) & $\delta_{\mathrm{CE},k+1}\delta_{\mathrm{CE},k} = 0$ and Gaussian elimination over $\Q$ & Ranks $(7,27,54)$; Betti $(2,2,3)$ \\
$\Sym^2(\ff_9^{\mathrm{sol}},\R)^{\ad}$ and $[\cw]$ & Invariant basis, closedness, image and kernel dimensions & $\dim = 4$; $\dim\im = 1$, $\dim\ker = 3$ \\
3-cycle certificate (Eq.~\eqref{eq:3cycle}) & $\partial_{\mathrm{CE}} c = 0$, $\cw(\cB) - C_u = \delta_{\mathrm{CE}}\xi$, $\operatorname{rk}(\delta_{\mathrm{CE},2}, C_u)$ & $\cw(\cB)(c) = C_u(c) = -1$; rk $28$ \\
$\ad_X$ termination (Eq.~\eqref{eq:adx-annih}) & Zero-eigenvalue nilpotency order at generic and zero-Cartan samples & Index $3$ (both samples) \\
$T^*\fsl_2(\R)$ (Table~\ref{tab:low-dim}) & Jacobi, $\dim\Sym^2$, Hochschild restriction, $\delta_{\mathrm{CE}}\xi_D = \cw(\cB_{\mathrm{coad}})$ & $\dim = 2 \to 1$; rk $+0$ vs.\ $+1$ \\
$T^*\fgl_2(\R)$ (Table~\ref{tab:low-dim}) & $\dim\Sym^2$, Hochschild restriction, $6/56$ entries of $\cw(\cB_{\mathrm{coad}})$, exactness & $\dim = 5 \to 4$; $\dim\im = 0$; exact \\
Cornulier $\fn_{12}$ (Rem.~\ref{rem:char0-nilp}) & Jacobi identity and $\ad$-invariance of $\cB_{12}$ on 12D 7-nilpotent algebra & Verified \\
\bottomrule
\end{tabular}
\end{table}

\section*{Data and Code Availability}

\begin{sloppypar}
All exact-rational verification code and deterministic output certificates supporting the computational statements in this paper are bundled under \texttt{anc/}: \texttt{anc/verify\_claims.py} (pure Python standard library using \texttt{fractions.Fraction}) and \texttt{anc/verification\_certificate.json}. Executing \texttt{python anc/verify\_claims.py} reproduces Table~\ref{tab:verif-h2math} and the computational columns of Table~\ref{tab:low-dim}. These cover the invariant, Hochschild, and exactness checks for rows $1$--$3$ and the Jacobi and invariance checks for row $4$; non-existence of scaling derivations and properties of $\fn_{12}$ citing~\cite{Cornulier2016} are theoretical inputs. The standalone Lean~4 / Mathlib~v4.36.0 formalization is publicly archived at \url{https://github.com/RuifengCao/higher-cartan-lean} (tag \texttt{v1.0.1}, commit {\small\texttt{d61269fd613c0e91d587c886c15b4bdaeb463db4}}); running \texttt{lake exe cache get}, \texttt{lake build}, and \texttt{lake env lean HigherCartan/Axioms.lean} reproduces all kernel checks and axiom audits. No Lean source files are duplicated inside \texttt{anc/}.
\end{sloppypar}

\end{document}